\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=27mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,xcolor,hyperref}
\definecolor{ink}{HTML}{154F5A}
\hypersetup{colorlinks=true,urlcolor=ink,linkcolor=ink,pdftitle={A frequency bound above 0.40465907379777827926 for union-closed families},pdfauthor={Kaibo Wang}}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F}
\newcommand{\head}[1]{\section*{\color{ink}#1}}
\newcommand{\para}[1]{\par\noindent\textbf{#1.}\enspace}
\begin{document}\emergencystretch=3em
\thispagestyle{empty}
{\sffamily\small\color{ink} EXTREMAL COMBINATORICS \hfill A28 / B472 \quad DECEMBER 2026}\par
{\color{ink}\hrule height 1.2pt}\vspace{12pt}
{\LARGE\bfseries A frequency bound above 0.40465907379777827926\\[4pt] for union-closed families\par}
\vspace{5pt}
{\large Kaibo Wang}\par
\begin{abstract}
We refine a computer-assisted frequency bound for union-closed
families by making two changes to the local entropy comparisons.
A Gram kernel with twelve features improves a strong-branch rate by
at least 1,455 integer units over all linear corrections in a specified
two-stage test. A wider choice of comparison cells improves two
intermediate templates without changing the sampling law.
We give the resulting bound as a function of the entropy deficit
and compare it with the preceding bound throughout the deficit interval.
\end{abstract}
\head{1\quad Frequency and entropy deficit}
Let $\F$ be a finite family of distinct sets, closed under unions and
containing a nonempty set. Let $X,Y$ be independent uniform draws from
$\F$, $m=|\F|$, and $H$ the entropy in nats. Define
\[
 P=\max_{i\in\bigcup\F}\Pr(i\in X),\qquad
 \delta=\begin{cases}
 1-H(X\cup Y)/\ln m,&m\ge2,\\
 0,&m=1.
 \end{cases}
\]
Closure implies $0\le\delta\le1$. If the ground set is infinite, retaining
one representative of each nonzero column pattern preserves the rows,
unions, entropy and maximum frequency.

\para{Theorem B472} Under the common sampling estimates of the companion
derivation, the resulting bound for every such family is
\[
 \boxed{P\ge d(1+\nu\delta),\qquad
 d=\frac{28260431190000}{69837631280011},\quad
 \nu=\frac{898339}{1398339}.}
\]
In particular,
\[
 \color{ink}\boxed{P>0.40465907379777827926.}
\]
The singleton case follows from $P=1$. For $m\ge2$, the top set occurs
as a union with probability at least $2/m-1/m^2>1/m$, so the union
law is nonuniform and $\delta>0$. The family-wise strict inequality
does not establish that the infimum of $P$ exceeds $d$.
\vfill
{\small\color{ink}\textbf{Scope.} This paper presents Sections 50.494--50.495
of \path{synthesis/Sampling.md} in the F25 sampling archive. Its earlier
analytical reductions and certificates are required for the full argument.
The original F25 volume gives the earlier bound $0.4045421277000024$.}
\newpage
\head{2\quad A quadratic correction on a fixed interval}
The common sampling argument evaluates several costs at the same
posterior risk. Separate minimization can assign incompatible risks to
those costs. The analysis also couples a forced slice of the input to the
ordinary union entropy through a common prediction law. These steps
require the specified marginals, conditional kernels and support.
Here we retain that construction and modify a single comparison in A26.

\para{The kernel} Use row 177u on the entire interval
$[.62810067077,.63189892039]$. Keep the original grid, mixture weights,
Gibbs terms, both tangent points, transfer rules, private cells, truncations
and posterior table. In addition to changing the linear corrections $A,G$
and the target rate, take the twelve vectors in \path{groupA28support.json}.
For piecewise linear hat functions $b_i$ put
\[
 f_j(x)=10^{-9}\sum_i z_{ji}b_i(x),\qquad
 k(x,y)=\sum_{j=1}^{12}f_j(x)f_j(y).
\]
Conditional on the ordinary histories in the sampling construction,
the two ordinary predictions are independent with the same law. Under
this law,
\[
 \E k(x,y)=\sum_{j=1}^{12}(\E f_j(x))^2\ge0 .
\]
It therefore suffices to subtract $k$ from the left side of the corner
test and establish the remaining inequality pointwise (E70).
Separate affinity on each cell preserves separate concavity. The vectors
must be common to the whole interval. Selecting them after observing
the prefix or the pair of cells would invalidate the argument.
The second empty-label slice uses the last column of this same kernel.

\para{Certified rate} The direct calculation at $.000900$ checks
23,544 corners and 233 private cells. The minimum integer slack is
35,971. The 3,824 truncation checks require no deduction. The second
slice of size $.000233$ within the same uniform label gives
\[
 r_{\rm Gram}=1272840+92754=1365594
 \qquad\text{in units of }10^{-9}.
\]
The corresponding B463 rate with its general increment is
$1344346+16437=1360783$. The difference of 4,811 units allows
an increase of 4,100 in the A26 offer, a reserve of 700 under (A25.1),
and 11 unused units. The late increment is 589 on each of slices
60 and 61. The local construction uses $.0011330$, while the general
A27 guarantee remains at $.0011337$.

\para{Scope of the comparison} We next allow arbitrary common linear
vectors on this interval and optimize both rates, keeping the direct and
second-slice tests fixed. Other quadratic corrections are set to zero.
We relax integrality and the upper bounds on $A$ and the slice entropy
coefficient, and ignore truncation costs.
\newpage
\head{3\quad A rational upper bound for linear corrections}
Use local scales $D=10^6$, $U=10^{13}$, $T=10^9$, $L=10^{11}$.
To distinguish local parameters from the frequency and entropy deficit,
write
\[
 s=595800,\quad d_0=900,\quad q=D-d_0,\quad \epsilon=233,\quad
 \Delta=2\epsilon(q-\epsilon)/q^2.
\]
Write $z_i$ for grid coordinates scaled by $U$, $F_i$ for the original
rounded-down binary entropies and $D_i=qz_i-(s-d_0)U$.
Use both endpoints $e\in\{62810067077,63189892039\}U/L$.
Relative to the original zero-Gram certificate with gross rate
$R_0=1272824$, let $X_i,Y_i$ denote changes in the integer corrections
$A_i,G_i$ multiplied by $T/U$. Write $r$ for the gross rate increase
and $I$ for the second-slice increment. Define
\[
\begin{aligned}
 B_{ij}(e)&=\frac{q}{2D^2U}\big[(De-qF_j)X_i-D_jY_i\\
 &\hspace{39mm}+(De-qF_i)X_j-D_iY_j\big],\qquad N=2D^2U^2/T .
\end{aligned}
\]
Let $V_{ije}$ be the minimum original integer slack over adjacent
rectangles at the given corner and endpoint. Subtracting the two original
payments and the endpoint charge yields
\[
 \frac eU r-B_{ij}(e)\le V_{ije}/N .\tag{A28.1}
\]
The corrections agree at both endpoints in the baseline test. To recover
the slack at a particular endpoint, add its price to the stored minimum
and subtract the smaller endpoint price. Retain all rounding independent
of $A,G,r$.

In the last column of the slice table, $F_{108}=0$ and
$D_{108}=(D-s)U$. Let $W_{ie}=v+ku$ be the original endpoint value.
Removing upward cost rounding and centering the two moment terms gives
\[
\begin{aligned}
 &\frac eU r-B_{i,108}(e)+\frac{eI}{U\Delta}
 +\xi\left(\frac{z_i}{U}-\frac{s-d_0-\epsilon}{q-\epsilon}\right)\\
 &\hspace{16mm}+\zeta\left(\frac{F_i}{U}-\frac{De}{(q-\epsilon)U}\right)
 \le W_{ie}/N .
\end{aligned}\tag{A28.2}
\]
The rational dual combines 40 direct and four slice constraints on 20
nodes. Exact elimination gives 44 positive weights $\lambda_b$. Multiplying
back cancels every $X_i,Y_i,\xi,\zeta$ and gives unit coefficients for
$r,I$. Hence
\[
 R_0+r+I\le R_0+\sum_b\lambda_b\,\mathrm{RHS}_b
 \le1364139.111968<1364140.
\]
The integer gap is at least $1365594-1364139=1455$. This ceiling applies
only to the specified two-stage test. It gives no upper bound for other
partitions, kernels or sampling laws, or for the entropy method as a whole.
\newpage
\head{4\quad The common clock and the strong branch}
Return to the notation of the common clock construction. In particular,
$D$ and $U$ below are the parameters of B472, independent of the integer
scales in Section 3. Use
\[
\begin{aligned}
 (a,V,h_1,h_0)&=(46000,6480,12500,1300),\\
 (\Omega,d_{\rm loss},z_0,z_1)&=(11200,4800,700,340).
\end{aligned}
\]
Combine the $3{,}400{,}000$ endpoint of N29 and the $3{,}900{,}000$
endpoint of N31 with weights $44/125$ and $81/125$. At $r=.008$ the
resulting parameters are
\[
\begin{aligned}
 \alpha&=3724000,& u&=38520,& NR_I&=2523170,\\
 y&=1628.623,& D&=21264.7086,&\eta&=78333093/93100000,\\
 U&=2025.1724,&c_{\rm trial}&=-27586.034,&h_{\max}&=1351.68,\\
 \widehat U&=-20318.8276,&\widehat c&=-49930.034.
\end{aligned}
\]
With $p=.4042$, the read-order cost is $Q(b)=415200+2080000(p-b)$.
The budget is $10985156.68$ and the expenditure is $10985105$.
The residual in (E233.1) is at least $60965.64$.

\para{Endpoint checks} The early computation covers 1,246 lines in
10,972 boxes. The auxiliary computation covers 156 lines in 1,833 boxes.
The residual integration uses the single substitution (B464b) on the
ten A27 slices. For slices 60 and 61, retain the entropy slope and
exchange term from the same A26 empty-label event, replace the ordinary
rate and retain the advance charge of 19,400. The posterior budgets,
intercepts and sampling rules remain unchanged.

\para{Clock windows} Of 15 recomputed windows, six on slices 60 and 61
allow the new line in risk bands 18 and 19. The three precision levels
account for nine, five and one windows. The complete allocation is
\begin{center}
\begin{tabular}{lrrrrrrr}\toprule
Source & Earlier & A21 & A22 & A23 & A26 & A28 & Total\\\midrule
Windows & 3338 & 10 & 78 & 144 & 58 & 15 & 3643\\\bottomrule
\end{tabular}
\end{center}
The 293 windows using the extended menu require the absolute late cost
on 80 risk intervals. Sixteen also use the A26 charges at $\beta=.01647$
and $\Gamma d_B\tau=14751.66$. The direct late checks cover 416 windows
grouped into 89 intervals, with 1,592 lines and 16,187 boxes.
The smallest net slack exceeds $5.012691$ at $(61,19)$ on
$[.36,.360025]$. The bound $\xi\le781467068/930068069<.85$ leaves
more than $.02476$ after the A11 and A19 charges, the additional $.015$
and the worst cost in (B407a).
\newpage
\head{5\quad Intermediate and weak branches}
\para{Cell lookup} For the refined grid $g_i$, allow an index $a$ with
$|a-i|\le4$ if $.715\le g_i\le.752$, and $|a-i|\le1$ otherwise.
For $i\le j$ keep valid pairs $a\le b$ and permit an exchange of the
two inputs. Apply the extension only to M-115full and M-117 after
checking that the marking rate is zero and U3 is inactive.

By B58--59, Section 1, and F15, Section 4, the index may depend
deterministically on the two ordinary prefixes and the initial labels.
Fix the experiment, table, weights, square parameters and offset row.
Use one candidate throughout each subrectangle with its full vector,
mixture and price. The actual predictions remain $x,y$ in the original
rectangle. Exchanging the inputs exchanges the middle two components.
The lookup does not change the sampling law. Each candidate satisfies
the pointwise inequality at the actual predictions. Deterministic tie
breaking is therefore admissible. The original endpoints still determine
entropy curvature and correction functions, so successive interpolation
in the two variables extends the corner tests to the whole rectangle.

\para{Four updated comparisons} Keep the ordinary empty-label mass
$.0011333$ from B470. Subdivide near $.811$ for M-96 and near $.737$
and $.724$ for the extended templates using the B468 rule.
For 120c, $35000(.5958-.0011333-.25)>12000$ under E181.
Count this once on the original $[.23,.25]$ interval. The table gives
intercept gains rounded down after retaining $1285000e$.
\begin{center}\small
\begin{tabular}{@{}llrrr@{}}\toprule
Row & Entropy interval & Risk coefficient & Rate & Gain\\\midrule
96 & $.365$--$.37$ & 62000 & 1885332 & 25398.16\\
120c & $.4975$--$.5$ & $-310000$ & 1747255 & 3241.71\\
115 & $.46666666$--$.46833333$ & $-310000$ & 1822025 & 5633.113293\\
 & $.46833333$--$.47$ & $-310000$ & 1811287 & \\
117b & $.48$--$.48166666$ & $-310000$ & 1815148 & 12314.88\\\bottomrule
\end{tabular}
\end{center}
The first pair uses 6,816 leaves. Of 5,441 leaves in the second pair,
187 select a candidate more than one step away on at least one axis.
In 64 leaves an original corner fails for every radius-one candidate
with the fixed supports and rounding rules.

\para{Posterior and weak comparisons} Split the 120b band $[.226,.23]$
at $.228$ and use one chord on each closed subinterval. Credit only
950 per extra line under E232. The intermediate check covers 220 boxes.
With $F=33069504/625\in[48000,56000]$, retain the B471 late increment
of 3,000. The 63 early and 13 late weak lines leave respective margins
of $5028.692345$ and $1322.390758$.
\newpage
\head{6\quad Controls and final elimination}
The control calculation restores all four previous comparisons and uses
the B472 multipliers in the three-point test (B451). With $r=1$ the
unnormalized masses at $0,\tfrac12,1$ are $.4042-b,2b,.594799-b$.
At the lower entropy endpoint use upper estimates for income and lower
estimates for costs. This gives the following upper bounds on slack.
\begin{center}
\begin{tabular}{lrr}\toprule
Row & Risk $b$ & Previous slack, upper bound\\\midrule
96 & .119036 & $-536.832594$\\
120c & .23001 & $-291.740959$\\
115 & .14999 & $-389.775805$\\
117b & .1806 & $-335.414913$\\\bottomrule
\end{tabular}
\end{center}
For M-96 the risk equals the old lower guarantee for $\E u(Q)$.
The other cases use no extra posterior term. The negative bounds exclude
these fixed certificates at the new parameters. They do not imply that
an actual union-closed family realizes the three-point law.

\para{Elimination} Subject to the common clock estimates of the companion
derivation, use the transfer in (227) and (439) with
\[
 K=\frac{1398339}{10^6},\qquad R=\frac{79318719989}{5\cdot10^{13}}.
\]
The combined inequality $P\ge d(1+\nu\delta)$ has coefficients
\[
 d=\frac{.4042K}{K-R}=\frac{28260431190000}{69837631280011},
 \qquad \nu=1-\frac1{2K}=\frac{898339}{1398339}.
\]
In particular, the decimal truncation is strict, since
\[
 10^{20}d-40465907379777827926
 =\frac{3547318612814}{69837631280011}>0 .
\]
For B471 the corresponding pair is
\[
 (d_0,\nu_0)=
 \left(\frac{28260471610000}{69837753070011},\frac{898341}{1398341}\right).
\]
Although $\nu$ decreases, the affine difference
$D(t)=d(1+\nu t)-d_0(1+\nu_0t)$ is positive at both endpoints:
\[
 D(0)>1.2691457282\cdot10^{-7},\qquad
 D(1)>1.49955\cdot10^{-9}.
\]
Thus $D(\delta)=(1-\delta)D(0)+\delta D(1)>0$ throughout $[0,1]$.
The first gain concerns the constant term alone. The result remains
below the conjectured universal bound of one half.
\newpage
\head{7\quad Reproducing the incremental checks}
The companion archive \path{Frankl-1274.zip} contains the baseline
volume, the common sampling derivation, the fixed rational inputs and
the earlier logs. The latest argument is in \path{synthesis/Sampling.md},
Sections 50.494 and 50.495. The original F25 PDF predates these sections.

From the extracted \path{F25-sampling} directory, run the following
commands in Bash with Python 3.11 or later. The dual check requires
access to Python source and tracing. Keep assertions enabled.
\begin{verbatim}
set -eo pipefail
sha256sum -c SHA256SUMS
cd synthesis
for f in groupA28{support,linear,early,aux,resid,late,clock,merge}
do
    python3 -IBSu "$f.py" | diff -u "$f.log" -
done
for f in b472_control b472_sheet b472b_sheet b472_middle \
         b472_w b472_merge
do
    python3 -IBSu "$f.py" | diff -u "$f.log" -
done
\end{verbatim}
The strong calculation uses \path{groupA28support.json}. The intermediate
and weak calculations require both B472 book files and the fixed
\path{b472w.46000.12500.6480.json} input. Keep the accompanying lookup,
row and trial modules in place.

\para{Verification boundary} The final merge reads upstream estimates
and archived outputs. Matching the logs checks reproducibility of this
increment. The common sampling reductions, earlier certificates and the
validity of the analytic transfer remain separate obligations. No
end-to-end Lean certification is claimed.

\head{References and source material}
{\small
\begin{enumerate}
\item K. Wang, \emph{Common sampling and frequency bounds for union-closed
families}, F25 working archive, \path{synthesis/Sampling.md}, especially
(227), (439), A26--A28 and B470--B472. English descriptive title.
\item K. Wang, \emph{A frequency bound for union-closed families},
F25 companion volume, 297 pp., in Chinese. See also the archive notes
\path{eve/OrdinaryGram.md}, \path{bwork/EarlyPrefix.md} and
\path{bwork/Reassign.md}.
\item W. Shao and Y. Zhou, \href{https://aixiv.online/html/2612.04396v1}{\emph{A frequency bound above 0.4042 for union-closed families}}, aiXiv 2612.04396v1, 2026.
\item C. D. Long, \href{https://github.com/long-mathematics/frankl-union-closed-sets/tree/c5f8c76dec11af78152b6fde354de157aa490a17/research/frequency/core-margin}{\emph{A global frequency bound above 0.40420516155}}, 2026.
\item C. D. Long, \href{https://github.com/long-mathematics/frankl-union-closed-sets/tree/7ac1786958e3d0b184d2c30c9e779b12e8be9db0/research/frequency/core-margin/joint/bands/blend}{\emph{A common entropy interval for two clock nodes}}, 2026.
\item J. Gilmer, \href{https://arxiv.org/abs/2211.09055}{\emph{A constant lower bound for the union-closed sets conjecture}}, 2022.
\item B. S. Ho, \href{https://arxiv.org/abs/2601.19327v1}{\emph{A generalization of Boppana's entropy inequality}}, 2026.
\end{enumerate}}
\end{document}